\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathrsfs,microtype,booktabs,enumitem,xurl}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}

\hypersetup{
  pdftitle={Tate--Shafarevich Finiteness Breaks on Number-Field Curves, Yet the Discrete Selmer Conjecture Holds},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\DeclareMathOperator{\Sha}{Sha}

\title[Tate--Shafarevich Finiteness and the Discrete Selmer Conjecture]{Tate--Shafarevich Finiteness Breaks on Number-Field Curves, Yet the Discrete Selmer Conjecture Holds}
\author{Dave Goel}

\begin{document}

\maketitle
\thispagestyle{empty}

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25489762}{December 21, 2026, 13:08 UTC}\footnotemark[1]
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
Let $K$ be the function field of a smooth geometrically integral
variety of positive dimension over a finitely generated field $k$
of characteristic zero. We use completions only at the prime
divisors of this variety. We prove that the localization map on
torsors has finite fibres for every algebraic group with solvable
identity component if and only if the transcendence degree of $K$
over the rationals is at least two. On every curve over a number
field, for each $m>1$ we construct a norm-one torus whose
Tate--Shafarevich group contains infinitely many independent classes
of order $m$. This answers a question of Harari and Szamuely
negatively even over $\Q(t)$. For abelian varieties finiteness
holds in every positive dimension. In fact specialization of
abelian torsors at any one closed point of a smooth base of good
reduction has finite kernel. We deduce the discrete Selmer conjecture
of Sa\"idi and Tamagawa and simultaneous specialization for the full
Tate module over finitely generated fields of characteristic zero.\footnotemark[2]
\end{abstract}
\footnotetext[1]{Public chronology (all times UTC; \href{https://github.com/david44hello/paper_tate-shafarevich-number-field-curves-discrete-selmer/tree/main/timestamps}{timestamp proofs} on GitHub):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]
\item \textbf{2026-12-21, 13:06 UTC} --- v1 (GitHub): Full PDF and \LaTeX{} source posted publicly at \url{https://github.com/david44hello/paper_tate-shafarevich-number-field-curves-discrete-selmer/tree/v1}
\item \textbf{2026-12-21, 13:11 UTC} --- v1 (Zenodo / DataCite DOI): Registered \href{https://doi.org/10.5281/zenodo.25489762}{doi:10.5281/zenodo.25489762} (latest version at \href{https://doi.org/10.5281/zenodo.25489761}{doi:10.5281/zenodo.25489761}).
\item \textbf{2026-12-27, 07:20 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25678633}{doi:10.5281/zenodo.25678633} (latest \href{https://doi.org/10.5281/zenodo.25489761}{25489761}) \textperiodcentered{} \href{https://github.com/david44hello/paper_tate-shafarevich-number-field-curves-discrete-selmer/tree/v2}{GitHub v2}
\end{itemize}}
\footnotetext[2]{\raggedright\renewcommand{\UrlFont}{\rmfamily}\mathchardef\UrlBigBreakPenalty=10000 Lean source link (when available):\\\url{https://github.com/david44hello/paper_tate-shafarevich-number-field-curves-discrete-selmer/tree/main/lean}}

\section{Introduction}

Consider the equation $N_{L/K}(x)=a$ for $a\in K^\times$ and a
finite extension $L/K$ of $K=\Q(t)$. Identify two right-hand sides
if their quotient is a
norm. For the extension obtained by adjoining
$\sqrt t,\sqrt{t-9},\sqrt{t-25}$, every fourth power of a nonzero rational
number is a norm over the completion at every closed point of the
projective line, including infinity. Yet the classes of $p^4$ for
all sufficiently large rational primes $p$ are independent of order
two. The valuations detecting them come from the primes of $\Q$.
What changes if one adjoins another independent variable to the
field of constants, while still testing just the closed points of
the line?

\subsection*{Results}
Let $k$ be finitely generated over $\Q$ and let $X/k$ be smooth,
geometrically integral and of positive dimension. Set $K=k(X)$.
Write $X^{(1)}$ for the codimension-one points, $K_v$ for the
completion at $v$ and
\[
 \lambda_{X,G}:H^1(K,G)\longrightarrow
          \prod_{v\in X^{(1)}} H^1(K_v,G),\qquad
 \Sha_X(G)=\lambda_{X,G}^{-1}(1).
\]
Here $G$ is an algebraic group of finite type over $K$. We use
pointed sets for noncommutative groups. For commutative $G$ we
also denote the trivial class by zero. All these valuations are
trivial on $k$. We impose no conditions at omitted divisors of a
compactification.

\newpage
\begin{theorem}\label{main}
The following are equivalent.
\begin{enumerate}[label=(\roman*)]
\item $\operatorname{trdeg}_{\Q}K\ge 2$.
\item $\lambda_{X,G}$ has finite fibres for every $G$ with solvable
identity component.
\item $\Sha_X(T)$ is finite for every norm-one torus $T$ of a
finite abelian extension of $K$.
\end{enumerate}
When (i) fails, for every integer $m>1$ one can arrange
$\bigoplus_{j\ge 1}\Z/m\subseteq\Sha_X(T)$ for a single such
torus depending on $m$.
\end{theorem}

The implication (ii) to (iii) is immediate. When (i) fails, $k$ is
a number field and $X$ a curve. Section~\ref{sec:curves} proves the
last assertion on its smooth projective completion. The classes
still pass all tests on $X$. We also construct examples with
everywhere good reduction. The implication (i) to (ii) is
Theorem~\ref{hi:solvable}; no finiteness theorem is claimed here for
arbitrary semisimple groups. Its abelian input is of independent interest.

\begin{theorem}\label{mainab}
For every abelian variety $A/K$, the group $\Sha_X(A)$ is finite,
including when $\operatorname{trdeg}_{\Q} K=1$. If $\mathcal A$
is an abelian scheme on a nonempty open $U\subseteq X$, specialization
on $H^1(U,\mathcal A)$ at any closed point of $U$ has finite kernel.
\end{theorem}

Section~\ref{sec:abelian} proves this and identifies the specialization
kernel on first cohomology with coefficients in the full Tate module.
In particular a single closed point can detect all these classes
simultaneously. For curves this answers the finitely generated
characteristic-zero case of Sa\"idi and Tamagawa's Question~1.7
and proves their discrete Selmer conjecture \cite{ST}.
The question for arbitrary Hilbertian fields is outside our scope.

\subsection*{Earlier results and the two roles of dimension}
Harari and Szamuely \cite[Theorem~1.1]{HS} prove finiteness on
curves for commutative groups defined over $k$ when $k$ is a number
field or the curve has a $k$-point. Their Question~1.2 asks for
finiteness for arbitrary groups of multiplicative type over $K$.
Their Example~4.6 gives an infinite kernel for a single test.
Our examples pass all tests simultaneously. In higher dimension
Rapinchuk and Rapinchuk \cite{Base} treat tori defined over $k$,
and Rapinchuk and Roy \cite{Roy} treat groups of multiplicative
type defined over $k$, under the same alternatives on the constants
or rational points. The arithmetic divisorial sets and the
hypothesis of type (F) on the base in \cite{RR} are different from
our setting.

For $\dim X\ge2$ we show that a general hyperplane section already detects
integral torus classes up to a finite kernel. We use a splitting
cover and the Picard groups of all its intermediate covers.
The connectedness needed here is a special case of Landesman's
Lefschetz theorem \cite{Landesman}. We give a direct argument for
the fixed cover.
For a curve over a field of positive transcendence degree we spread
the curve to a surface. The new vertical valuations are absent
from $\lambda_{X,G}$. We test their valuation classes by lifting
closed points of the special fibres to horizontal curves with
prescribed decomposition group. The residue fields of the base
curve of this surface are Hilbertian. Over a finite field a closed point can have only a cyclic
decomposition group in an \'etale Galois cover.

For abelian varieties, Sa\"idi and Tamagawa \cite{ST} prove
finiteness at fixed exponent over curves, and finiteness for
essentially isotrivial varieties. Our proof uses the geometric
Brauer finiteness assertion of \cite[Theorem~1.2]{Goel}, combined
with Qin's open restriction theorem \cite[Proposition~2.1]{Qin}.
Descent along the constant trace bounds the exponent of the
specialization kernel. A finite-level Kummer argument then gives
finiteness. The norm counterexamples and the results for tori alone
are independent of the geometric Brauer input.
\section{Infinitely many classes on curves}\label{sec:curves}

Here $k$ is a number field, $C/k$ is a smooth projective geometrically
integral curve and $K=k(C)$. Given a finite separable extension $L/K$,
write $T_{L/K}$ for the kernel of the norm on
$\operatorname{Res}_{L/K}\mathbf G_m$. By Hilbert 90,
\[
 H^1(K,T_{L/K})=K^\times/N_{L/K}L^\times .
\]
After completion we use the norm of the whole product $L\otimes_K K_v$.
In particular a norm from one factor suffices, by taking $1$ in the others.

\begin{lemma}\label{norm:number}
Let $E'/E$ be an abelian extension of number fields with group $B$
of exponent dividing $m$. Then $(E^\times)^{m^2}\subset N_{E'/E}E'^\times$.
\end{lemma}
\begin{proof}
At each place, the quotient by local norms has exponent dividing $m$
by local reciprocity for the decomposition group
\cite[Ch.~I, Theorem~1.1(b)]{CFT}, with the real case immediate.
Thus $a^m$ is everywhere locally a norm for $a\in E^\times$.
The obstruction to being a global norm lies in the knot group
of the extension. By Tate's theorem its dual embeds in
$H^3(B,\Z)$, which for abelian $B$ is isomorphic to
$\operatorname{Hom}(\bigwedge^2 B,\Q/\Z)$
\cite[Theorem~6.1 and Lemma~6.4]{FLN}.
This group is killed by $m$, so the obstruction vanishes for $a^{m^2}$.
\end{proof}

\begin{lemma}\label{norm:local}
Suppose $L/K$ is abelian of exponent dividing $m$. For every
$v\in C^{(1)}$ with ramification index $e_v$ and every $a\in k^\times$,
the element $a^{m^2 e_v}$ is a norm over $K_v$. In particular
$a^{m^3}$ is a norm at every such $v$.
\end{lemma}
\begin{proof}
Fix one place $w$ above $v$. The residue extension $E'/E$
of $L_w/K_v$ is an abelian extension of number fields of exponent
dividing $m$. The inertia group is cyclic since the residue
characteristic is zero, so $e_v\mid m$. By Lemma~\ref{norm:number}
choose a residue norm equal to $a^{m^2}$ and lift the element giving
it to a unit $u$ of $L_w$. Modulo the maximal ideal,
$N_{L_w/K_v}u$ is the $e_v$-th power of the residue norm:
each residue automorphism occurs $e_v$ times. The quotient of
$a^{m^2 e_v}$ by this norm is a principal unit of $K_v$.
It has a $[L_w:K_v]$-th root in $K_v$ by Hensel's lemma,
so is itself the norm of a scalar.
\end{proof}

\begin{lemma}\label{norm:vertical}
Suppose $L$ is the function field of a geometrically integral
cover of $C$ of degree $n$. For all but finitely many rational primes
$p$ there is a discrete valuation $\nu_p$ of $K$ such that
\[
  \nu_p|_{\Q^\times}=\operatorname{ord}_p,\qquad
  \nu_p(N_{L/K}L^\times)\subset n\Z .
\]
\end{lemma}
\begin{proof}
On removing the branch points the normalization gives a finite
\'etale cover of degree $n$. Spread it out over a nonempty open
of the ring of integers of $k$. Shrinking the open, both source
and target are smooth with geometrically integral nonempty fibres,
by openness after spreading out the geometrically integral generic
fibres. The generic point of each target special fibre gives a DVR
with a single prime upstairs of residue degree $n$. The valuation
of a norm is therefore $n$ times the upstairs valuation. Outside
the finitely many excluded rational primes and those ramified in $k$,
choose any prime of $k$ above $p$. Smoothness makes $p$ a uniformizer
at the corresponding generic point.
\end{proof}

\begin{proposition}\label{norm:curve}
For each $m>1$ there exists a Galois extension $L/K$ with
group $(\Z/m)^4$, geometrically connected over $k$, such that
$\Sha_C(T_{L/K})$ contains $\bigoplus_{i\ge1}\Z/m$.
\end{proposition}
\begin{proof}
First assume such a geometric extension has been chosen.
For each $p$ in Lemma~\ref{norm:vertical} take the class of
$p^{m^3}$. It belongs to $\Sha_C$ by Lemma~\ref{norm:local},
and its $m$-th power is the norm of $p$. In any finite relation
the valuation at $p$ gives $m^4\mid m^3 b_p$, where $b_p$ is
the corresponding coefficient. Thus all coefficients vanish modulo
$m$, as required.

Here is a construction that works without roots of unity in $k$.
First work over $k(t)$. Set $F=k(\zeta_m)$ with Galois group
$\Gamma$ and cyclotomic character $\chi:\Gamma\to(\Z/m)^\times$.
Choose four elements $a_i\in F$ with pairwise disjoint free
$\Gamma$-orbits, for example suitable translates of a primitive
element by constants in $k$. Over $F(t)$ adjoin
\[
       x_{i,\sigma}^m=t-\sigma(a_i)\qquad
              (1\le i\le4,\ \sigma\in\Gamma).
\]
The simple zeros show independence modulo $m$-th powers even over
$\bar k(t)$. By Kummer theory the group over $F(t)$ is freely
generated as a $\Z/m$-module by the automorphisms $e_{i,\sigma}$
multiplying just $x_{i,\sigma}$ by $\zeta_m$. The full group over
$k(t)$ is a semidirect product, since $\tau\in\Gamma$ lifts by
sending $x_{i,\sigma}$ to $x_{i,\tau\sigma}$ and acting on the
coefficients. The defining equations suffice by the degree just
computed. Conjugation sends $e_{i,\sigma}$ to
$\chi(\tau)e_{i,\tau\sigma}$. Sending $e_{i,\sigma}$ to
$\chi(\sigma)^{-1}$ times the $i$-th standard vector and the lifted
$\Gamma$ to zero thus defines a quotient $(\Z/m)^4$.
The geometric group still surjects, giving a geometrically connected
cover of the line.

Choose a nonconstant map $C\to\mathbf P^1_k$. By a projective
linear transformation over $k$ arrange that its branch set and
that of the constructed cover are disjoint. This avoids finitely
many proper closed conditions. Over $\bar k$ any common subextension
is unramified everywhere over the projective line, hence trivial by
Riemann--Hurwitz. As the constructed extension is Galois this implies
linear disjointness. Pullback therefore has the required group
and geometric connectedness.
\end{proof}

\paragraph{A seven-dimensional torus over $\Q(t)$.}
Take the square roots of $t,t-9,t-25$. The degree is eight even
geometrically, by the three distinct simple zeros. At each finite
branch point the two nonvanishing differences are signed squares,
so the local degree is at most four. At infinity the three functions
have the same square class, since their ratios are principal units.
At these places fourth powers are norms of scalars in a field factor.
At every other place Lemma~\ref{norm:local} gives the same result
for fourth powers of constants. Lemma~\ref{norm:vertical} now detects
infinitely many independent classes of order two represented by $p^4$.

\paragraph{Everywhere good reduction.}
Fix a smooth projective genus-two curve over a number field.
After a finite extension $k$ of that field, assume the curve has a
rational point, $\mu_m\subset k$ and all $m$-torsion on the Jacobian
is rational. Choose divisors $D_1,D_2,D_3$ over $k$ representing
three members of a $\Z/m$-basis of this torsion. The rational point
ensures line bundle classes descend. Write
$\operatorname{div}(f_i)=mD_i$ with $f_i\in k(C)^\times$.
The $f_i$ remain independent modulo $m$-th powers over $\bar k(C)$,
since a relation would give a principal linear combination of the
$D_i$. Adjoining their $m$-th roots gives a geometrically connected
$(\Z/m)^3$-cover, \'etale because all the orders are multiples of $m$.
The norm-one torus extends over the entire curve by taking the
relative norm kernel, which is a split torus \'etale locally.
Use $p^{m^2}$ in the preceding argument, since $e_v=1$ everywhere
and the degree is $m^3$.
\section{Specialization of abelian torsors}\label{sec:abelian}

Let $U$ be a smooth geometrically integral variety over a finitely
generated extension $k$ of $\mathbf Q$, with function field $K$.
Let $\mathcal A/U$ be an abelian scheme with generic fibre $A$.
We use \'{e}tale cohomology.  Write $\bar U=U_{\bar k}$ and
$G_k=\operatorname{Gal}(\bar k/k)$.

\begin{theorem}\label{ab:point}
For every closed point $c$ of $U$ the kernel of
\[
 H^1(U,\mathcal A)\longrightarrow H^1(k(c),\mathcal A_c)
\]
is finite.
\end{theorem}

We recall two extension facts used below. A rational section of an
abelian scheme on a smooth integral base extends uniquely
(cf.\ \cite[\S 2, p.~3]{AbTrace}). Indeed, in characteristic zero one
can resolve the rational map by successive blowups in smooth centres,
working locally on the base. Each exceptional projective fibre maps
to a point since an abelian variety contains no rational curves.
Thus the reduced image of the graph over the preceding base is proper
and quasi-finite over that base, hence finite, and is birational to it.
Normality gives descent at each step. The argument on a smooth source
over the base also extends homomorphisms between generic fibres of
abelian schemes, by applying it to a section of the pullback and
using uniqueness for the group law. For a torsor one trivializes
\'{e}tale locally and glues by uniqueness. In particular
$\mathcal A(U)=A(K)$ and $H^1(U,\mathcal A)$ injects into $H^1(K,A)$,
so is torsion. These facts apply over $\bar k$ as well.

\begin{lemma}\label{ab:geom}
The group $H^1(\bar U,\mathcal A)^{G_k}$ is finite.
\end{lemma}
\begin{proof}
For this lemma we may shrink $U$ to a nonempty open on which
$\mathcal A$ is projective, by generic injectivity over $\bar k$.
Put $Y=\mathcal A^\vee$. It is smooth and geometrically integral
over $k$. A smooth projective variety birational to $Y$ exists by
resolution in characteristic zero. Apply \cite[Theorem~1.2]{Goel}
to this variety and \cite[Proposition~2.1]{Qin} to a common dense
open in both varieties. This gives
\[
 \operatorname{Br}(Y_{\bar k})^{G_k}\ \text{finite}.
\]

For $f:Y_{\bar k}\to\bar U$ put
$\mathcal P=R^1f_*\mathbf G_m$, the relative Picard sheaf.
We use the normalized lift of \cite[\S 4]{GoelPos}.
Since $f_*\mathbf G_m=\mathbf G_m$ and $f$ has the zero section $e$,
pullback is split injective on cohomology of $\mathbf G_m$.
Consequently all differentials into the bottom row of Leray vanish.
The term $H^1(\bar U,\mathcal P)$ survives and is the quotient of
the first filtration step in $H^2(Y_{\bar k},\mathbf G_m)$ by
$f^*H^2(\bar U,\mathbf G_m)$. Replacing a lift $b$ by
$b-f^*e^*b$ embeds this quotient $G_k$-equivariantly in
$H^2(Y_{\bar k},\mathbf G_m)$.

Biduality identifies $\mathcal A_{\bar U}$ with the subsheaf
of fibrewise algebraically trivial classes in $\mathcal P$.
The map $1-[-1]^*$ on $\mathcal P$ lands in this subsheaf and
restricts to multiplication by two there. In fact on each geometric
fibre inversion acts by $-1$ on $\operatorname{Pic}^0$ and trivially
on its quotient in the Picard group. The latter follows, for instance,
by sending a line bundle $L$ to the homomorphism
$x\mapsto t_x^*L\otimes L^{-1}$, where $t_x$ is translation.
Inversion acts on both source and target by $-1$
\cite[\S\S 9--10, 20]{AbMilne}.
Therefore the map from $H^1(\bar U,\mathcal A)$ into
$H^1(\bar U,\mathcal P)$ has kernel killed by two.
This kernel is finite by Kummer and finiteness of
$H^1(\bar U,\mathcal A[2])$ for the finite \'{e}tale sheaf
$\mathcal A[2]$. The image under the normalized lift is torsion,
hence lies in the Brauer group. Taking invariants proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{ab:point}]
We first bound the exponent of the kernel. Put
$M=\mathcal A(\bar U)=A(\bar k(U))$ and let
$\tau:B_K\to A$ be the $K/k$-trace. Since $K/k$ is regular and
the characteristic is zero, $\tau$ is injective and the trace
commutes with extension of constants to $\bar k$. Lang--N\'eron
over $\bar k$ gives an exact sequence of discrete $G_k$-modules
\[
 0\longrightarrow B(\bar k)\xrightarrow{\tau}M
 \longrightarrow L\longrightarrow 0,\qquad
 L\ \text{finitely generated}
\]
by \cite[Theorems~2.1, 6.8 and 6.12]{AbTrace}.
To see that $H^1(k,L)$ has bounded exponent, pass to a finite Galois
extension trivializing the action. Continuous homomorphisms into $L$
have image in its finite torsion subgroup. Apply corestriction.

By Lemma~\ref{ab:geom} and Hochschild--Serre a fixed positive
multiple of every class in $H^1(U,\mathcal A)$ comes from $H^1(k,M)$.
By the exponent bound a further fixed multiple comes from
$H^1(k,B)$. By Poincar\'e reducibility \cite[Proposition~12.1]{AbMilne}
there is a homomorphism $h:A\to B_K$ with $h\tau=[r]$ for some
$r>0$. Both maps extend over $U$ and their composite remains $[r]$.
If the original class specializes to zero at $c$, so does the image
of the resulting $b\in H^1(k,B)$. This specialization is
$\tau_{c,*}\operatorname{res}_{k(c)/k}b$, by functoriality.
Applying $h_c$ and corestriction gives $r[k(c):k]b=0$.
Thus a common positive integer $n$ kills the kernel.

To pass to finiteness set $F=\mathcal A[n]$. The kernel of
$H^1(U,F)\to H^1(k(c),F_c)$ is finite. Indeed $H^1(\bar U,F)$
is finite, so by Hochschild--Serre it suffices to treat classes
inflated from $H^1(k,F(\bar U))$. Over a finite Galois extension
$k'/k$ containing $k(c)$ and trivializing both coefficient groups,
evaluation at a chosen geometric point over $c$ is injective on
coefficients since $\bar U$ is connected. It remains injective on
continuous homomorphisms from $G_{k'}$. Thus the classes in question
that specialize to zero come from the finite group
$H^1(\operatorname{Gal}(k'/k),F(\bar U))$.
Finally, each element of the original kernel has a Kummer lift to
$H^1(U,F)$ specializing into $\mathcal A_c(k(c))/n$, a finite group
by Mordell--Weil. There are only finitely many such lifts.
\end{proof}

\begin{lemma}\label{ab:extend}
A class in $H^1(K,A)$ integral over the completed local rings
at all prime divisors of $U$ extends uniquely to $H^1(U,\mathcal A)$.
If the class vanishes over $K_v$ for one such divisor $v$, its
extension restricts to zero on the smooth locus of that divisor.
\end{lemma}
\begin{proof}
Let $n$ kill the class and lift it to $H^1(K,A[n])$. For a completed
local ring $R$ as in the statement, an integral representative is killed
by $n$ by the valuative criterion applied to the corresponding proper
torsor. Thus it lifts over $R$. The difference over $K_v$ between
the two lifts is Kummer from $A(K_v)/n=\mathcal A(R)/n$,
so the chosen global lift is unramified at $v$.
The normalization in the finite \'{e}tale torsor is finite by
excellence and \'{e}tale in codimension one, as may be checked after
completion. Purity of the branch locus \cite[Tag 0BMB]{AbStacks}
makes it \'{e}tale everywhere. The action and torsor isomorphism
extend by normality. Its image gives the asserted extension, unique
by generic injectivity. If the generic class vanishes over $K_v$,
properness gives a section over $R$, hence over the residue field.
The extension property on the smooth locus proves the last assertion.
\end{proof}

In particular, when $\dim U>0$, imposing integrality at every
prime divisor and triviality at one fixed prime divisor of $U$
leaves only finitely many classes. Indeed, apply
Theorem~\ref{ab:point} at a closed point of its smooth locus.
For an arbitrary abelian variety over $K=k(X)$ we may choose a
nonempty good open $U\subset X$ before making these tests. This proves
finiteness with local triviality at all prime divisors of $X$,
with no restriction on reduction outside $U$.

\begin{corollary}\label{ab:tate}
For every closed point $c$ and every nonempty set of primes $\Sigma$,
the kernel of
\[
 H^1(\pi_1(U),T^\Sigma A)\longrightarrow
 H^1(G_{k(c)},T^\Sigma\mathcal A_c)
\]
is the $\Sigma$-completion of
$\ker(A(K)\to\mathcal A_c(k(c)))$. Here $T^\Sigma$ denotes
the product of the corresponding Tate modules and group cohomology
is continuous. A Zariski dense set of closed points gives injectivity
simultaneously for all $\Sigma$.
\end{corollary}
\begin{proof}
Taking inverse limits in Kummer gives
\[
 0\to A(K)^{\wedge,\Sigma}\to H^1(\pi_1(U),T^\Sigma A)
 \to T^\Sigma H^1(U,\mathcal A)\to0 .
\]
Indeed $H^1$ of each finite locally constant coefficient sheaf agrees
with fundamental group cohomology, the groups of invariant torsion
points at each finite level are finite, and the left Kummer terms
have surjective transition maps. Compare with the sequence at $c$.
The map of right terms is injective by Theorem~\ref{ab:point}.
Both groups of points are finitely generated, so completion preserves
the kernel on the left.

For the density assertion choose a prime $\ell$ not dividing the order
of the torsion in $A(K)$. Retain the finite quotient of $\pi_1(U)$
acting on $\mathcal A[\ell]$ and on the $\ell$-division torsors of
a finite set of generators. A Zariski dense set of closed points
has full image in this quotient by Hilbert irreducibility.
Indeed, on any nonempty affine open use a generically \'{e}tale Noether normalization,
shrink to a finite \'{e}tale map and specialize the composite connected
cover to a connected fibre over a $k$-point of the target.
For each such $c$, the group $\mathcal A_c(k(c))[\ell]$ vanishes
and specialization on $A(K)/\ell$ is injective by Kummer and
inflation from the finite quotient. An element of the Mordell--Weil
kernel therefore divides repeatedly by $\ell$ inside the kernel.
It must be torsion, and torsion specializes injectively since
$\mathcal A[m]$ is finite \'{e}tale for every $m>0$.
\end{proof}

For curves, Corollary~\ref{ab:tate} answers the part of
\cite[Question~1.7]{ST} concerning \cite[Proposition~1.2]{ST}
in characteristic zero, including the full Tate module.
Moreover the finiteness just proved gives
$T_\ell\Sha_U(A)=0$ for every prime $\ell$, where $\Sha_U(A)$
uses the completions at all closed points of $U$.
By \cite[Proposition~3.7]{ST} this proves their discrete Selmer
conjecture \cite[Conjecture~3.8]{ST} in this setting. In particular
the full Selmer classes whose local specializations all come from
actual residue-field points are exactly the Kummer classes of $A(K)$.
\section{Specialization at a divisor and the role of the constant field}
\label{hi:section}

Let $U$ be a smooth geometrically integral quasi-projective variety of
positive dimension over a finitely generated extension $k$ of $\Q$,
with function field $K$. For $v\in U^{(1)}$ write $R_v$ for the
completed local ring, with fraction field $K_v$ and residue field $k(v)$.
For a smooth group over $U$, call a class over $K$ \emph{integral on
$U$} if at each such $v$ its image comes from $H^1(R_v,-)$.
We use the same letter for a group scheme and its generic fibre.
For a torus $T$ we write $I_U(T)$ for this subgroup of $H^1(K,T)$.

\subsection{Tori and the divisor modules of a splitting cover}

Suppose $T$ splits on a connected finite \'etale Galois cover $V/U$
with group $F$. Write $L=k(V)$, let $l$ be the algebraic closure
of $k$ in $L$, and write $M$ for the cocharacter lattice, with its
$F$-action. Thus $V$ is geometrically integral over $l$. All tensors
below are over $\Z$, with diagonal actions.

\begin{lemma}\label{hi:constants}
The natural map
\[
   H^1(F,M\otimes l^\times)\longrightarrow
   H^1(F,M\otimes L^\times)=H^1(K,T)
\]
has finite kernel and its image has finite index in $I_U(T)$.
\end{lemma}
\begin{proof}
The equality follows from Hilbert 90 and inflation--restriction.
Write $E=\mathcal O(V)^\times$, $P$ for the principal divisors on
$V$ and $\operatorname{Div}V$ for its group of Weil divisors.
The group $E/l^\times$ and the Picard groups of $V$ and of every
$V/H$ for $H\le F$ are finitely generated. Indeed these intermediate
covers are smooth and quasi-projective. Over their respective fields
of constants take smooth projective compactifications. Boundary
valuations detect units modulo constants, and restriction on Picard
groups is surjective by taking closures of divisors. On a smooth
projective compactification, the Picard group injects into the
geometric Picard group by Hilbert 90. Its image in the
N\'eron--Severi group is finitely generated, and the kernel lies in
the rational points of the Picard variety, finitely generated by
Mordell--Weil over the field of constants.

The integral subgroup is exactly the kernel of the valuation map
\[
 H^1(F,M\otimes L^\times)\longrightarrow
 H^1(F,M\otimes\operatorname{Div}V).
\]
In fact Shapiro's lemma identifies each orbit component with
$H^1(F_w,M)$, where $w$ is a prime above $v$ with decomposition
group $F_w$. Cohomology here commutes with direct sums since $F$
is finite. The corresponding map takes valuations of the local
cocycle. The extension of completed rings is unramified, and a
uniformizer downstairs splits the valuation sequence equivariantly.
The unit summand in degree one describes exactly the integral
classes by descent, since the split torus has trivial $H^1$ over
the splitting DVR. In particular an integral class has well-defined
reduction and $H^1(R_v,T)\to H^1(K_v,T)$ is injective.

The kernel of the map on $H^1(F,-)$ from $M\otimes P$ to
$M\otimes\operatorname{Div}V$ is a quotient of
$(M\otimes\operatorname{Pic}V)^F$ killed by $|F|$, hence finite.
By the sequence for principal divisors, the image of
$H^1(F,M\otimes E)$ therefore has finite index in $I_U(T)$.
Passing from $l^\times$ to $E$ on $H^1$ has finite kernel and
cokernel by the same finite generation and annihilation argument
applied to $M\otimes(E/l^\times)$.

For the remaining kernel, put
\[
 B=\frac{(M\otimes\operatorname{Div}V)^F}
          {\operatorname{div}((M\otimes L^\times)^F)} .
\]
We claim $B$ is finitely generated. For a prime $Q$ on $V$ with
stabilizer $H$, the invariants supported on its orbit are the sums
$\sum_{g\in F/H}g(m\otimes Q)$ with $m\in M^H$.
The pullback of the image prime on $V/H$ is precisely $Q$, since
the orbit under $H$ consists of this one prime and the quotient
is \'etale. For fixed $H,m$, pulling back divisors, tensoring
with $m$ and summing over $F/H$ gives a map to $B$ factoring
through $\operatorname{Pic}(V/H)$. Indeed for a principal divisor
the same sum on the defining function gives an invariant tensor.
The finitely many subgroups and a basis of each $M^H$ suffice.
This proves the claim. The kernel from $H^1(F,M\otimes E)$ to
$H^1(F,M\otimes L^\times)$ identifies with the subgroup of $B$
represented by $(M\otimes P)^F$, and is killed by $|F|$. It is
therefore finite.
\end{proof}

\begin{proposition}\label{hi:special}
Suppose $\dim U\ge2$. For a general hyperplane section $D$ in
a fixed quasi-projective embedding, restriction to $K_D$ has
finite fibres on the integral classes of a semiabelian scheme
\[
                 1\longrightarrow T\longrightarrow S
                   \longrightarrow A\longrightarrow 1
\]
over $U$, where $A$ is an abelian scheme and $T$ is a torus as above.
\end{proposition}
\begin{proof}
We check the choice of $D$ over $\bar k$. Take $Y$ to be
$U_{\bar k}$ or any connected component of $V_{\bar k}$. The map
$q:Y\to\mathbf P^N$ through $U_{\bar k}$ is quasi-finite, and
$Y$ is integral of dimension $d=\dim U\ge2$. The inverse image
of a general hyperplane is smooth of pure dimension $d-1$ by
Bertini and \'etaleness. It is nonempty since a general hyperplane
meets the image closure in dimension $d-1$ and its boundary in
smaller dimension.

Consider triples $(y_1,y_2,H)$ with $y_i\in Y$ and $H$ a hyperplane
containing both images. Over pairs with distinct images this is a
projective bundle of fibre dimension $N-2$, irreducible of dimension
$2d+N-2$. The locus of equal images contributes at most $d+N-1$
dimensions by quasi-finiteness. Thus over the generic hyperplane
the square of the section has only one irreducible component:
each component there has dimension $2d-2$ and its closure has
dimension $2d+N-2$. If the geometric generic section had several
components, pairs on the same component and pairs on distinct
components would give two disjoint nonempty Galois-stable unions of
components of this square, a contradiction. Smoothness now gives
geometric integrality, which holds on an open set of hyperplanes
by spreading out.

Intersect the finitely many opens and their conjugates and take
a $k$-rational hyperplane there. Thus $D$ is smooth and geometrically
integral, and $W=V\times_U D$ remains geometrically integral over
$l$. In particular $W/D$ still has group $F$ and the constants of
$k(W)$ are exactly $l$.

For $S=T$ it suffices by Lemma~\ref{hi:constants} to test cocycles
from $M\otimes l^\times$. They are units at the unique prime over
$D$. Local vanishing implies vanishing after reduction, which on
these cocycles is the natural map to $H^1(F,M\otimes k(W)^\times)$,
by descent over the unramified extension. Its kernel is finite by
Lemma~\ref{hi:constants} applied to $W/D$.

For general $S$ it suffices to consider the kernel. The images in
$H^1(K,A)$ form a finite set by Lemma~\ref{ab:extend} and
Theorem~\ref{ab:point}. Indeed an integral class extends
over $U$. If trivial over $K_D$, its restriction to $D$ is
generically trivial by properness and hence trivial by Weil extension,
so we can use one fixed closed point of $D$.

Subtract within a fibre over $H^1(K,A)$ and lift the difference to
$b\in H^1(K,T)$. This lift is integral. At each $v$ its integral
$S$-image maps to a generically trivial $A$-torsor over $R_v$,
trivial by properness. Take an integral torus lift there. Any
difference from $b_v$ comes from $A(K_v)=A(R_v)$ by the connecting
map, so is integral as well. This argument also works over any DVR
to which the sequence extends. At $D$, the class $b_D$ belongs to
the connecting image of $A(K_D)$. This image is killed by $|F|$
and is finite, since reduction on $A(R_D)$ has kernel divisible
by $|F|$ by \'etaleness of multiplication and Hensel's lemma,
and $A_D(k(D))$ is finitely generated. The torus case now suffices.
\end{proof}

\subsection{Curves over fields of positive transcendence degree}

We will also need local values that vary with a point of a finite
cover. This allows disconnected groups without imposing any
additional places on $K$.

\begin{proposition}\label{hi:choices}
Assume $\operatorname{trdeg}_{\Q} K\ge2$, allowing $\dim U=1$.
Let $S$ be a semiabelian extension of $A$ by $T$ over $U$
as above, let $C\to U$ be finite \'etale and
let $z\in H^1(C,S_C)$. There are only finitely many
$a\in H^1(K,S)$ such that for every $v\in U^{(1)}$,
\[
              a_v=c_v^*z \quad\text{for some }c_v\in C_K(K_v).
\]
\end{proposition}
\begin{proof}
These values are integral by properness of $C/U$, with finitely
many possibilities at each $v$. In dimension at least two use
Proposition~\ref{hi:special}. Suppose now that $U$ is a curve.
Its constant field has positive transcendence degree. The images
in $H^1(K,A)$ form a finite set by extending the integral classes
and using any one closed point as above, this time with finitely
many possible specializations. Fix one fibre and subtract one
representative in it. Lift each difference to $b\in H^1(K,T)$.
As before, $b$ is integral on $U$ and its local values at each
fixed $v$ form a finite set, since they lie over finitely many
differences and the connecting image of $A(K_v)$ is finite.

Choose a finitely generated subfield $k_0$ algebraically closed
in $k$ with $\operatorname{trdeg}_{k_0} k=1$, by taking relative
algebraic closure after omitting one member of a transcendence
basis. Write $k=k_0(B)$ for a smooth geometrically integral
curve $B$. Spread $U$ to a smooth quasi-projective surface
$\mathcal U\to B$ with geometrically integral curve fibres,
shrinking $B$ as necessary. Spread the whole sequence, the
splitting cover $\mathcal V/\mathcal U$ with group $F$, the
finite cover and its torsor $z$ at the same time. These choices
are independent of $b$. We claim that $b$ is integral on
$\mathcal U$. This is known at horizontal primes.

Let $Y=\mathcal U_s$ be a vertical prime, $s$ a closed point of
$B$, and let $Z$ be a component of $\mathcal V_s$ with
stabilizer $H\le F$. Then $Z/Y$ is a connected finite \'etale
Galois cover with group $H$. Represent $b$ by a cocycle with
values in $M\otimes L^\times$. Near the generic point of each
component of $\mathcal V_s$, every coordinate of every cocycle
entry is a power of a uniformizer at $s$ times a unit, since
$\mathcal V\to B$ is smooth. Remove from $Y$ the images of
the exceptional closed sets on all these components at once.

There is a closed point $y$ of the remaining open over which
$Z$ has connected fibre. Indeed $k(s)$ is Hilbertian, and on
an affine open we can compose the cover with a finite dominant
map to the affine line and apply Hilbert irreducibility to the
composite, avoiding its branch locus. Choose a DVR $R$ mapping
to $\mathcal U$ with closed point $y$, residue field $k(y)$
and uniformizer the one at $s$, whose fraction field $J$ is
finite over $k$. To see this, take a relative \'etale coordinate
near $y$ sending $y$ to zero. Such a function is obtained by
lifting a local parameter of the smooth fibre at the separable
point $y$. Its zero locus is \'etale over $B$ near $y$.
Take $R$ to be the local ring of this locus at $y$.

The generic point of $\operatorname{Spec}R$ maps to a closed
point $v$ of $U$ with $k(v)\subset J$. The reduction of $b_v$
in $H^1(k(v),T_v)$ becomes integral over $R$ after extension
to $J$. Indeed its $S$-image is the difference of two evaluations
of $z$ at $k(v)$-points of the finite cover, by reducing the
given local identities. For this reduction, note that
$H^1(R_v,S)\to H^1(K_v,S)$ is injective by properness for $A$,
the torus injection and $A(R_v)=A(K_v)$.
Both points extend over $R$ by finiteness. Apply the DVR lifting
argument of Proposition~\ref{hi:special}.

To compare the two valuations, pull the splitting cover back
to $\widehat R$. Its generic fibre maps onto the entire fibre
over $v$, by extension of residue fields. Each branch specializes
over $y$, so the local expressions above show that all cocycle
entries are units at every point over $v$ on $V$: the uniformizer
at $s$ is invertible there. By finiteness they give a cocycle of
units over a neighbourhood of $v$. Evaluating this cocycle on
the generic fibre over $\widehat R$ thus gives exactly the
reduction at $v$ extended to $\operatorname{Frac}\widehat R$.
Take the component through the unique point of $Z$ over $y$.
It is a connected finite \'etale cover of $\widehat R$ with
group $H$. On restricting to $H$, the valuation of each evaluated
entry equals its order along $Z$, since the same uniformizer is
used. Integrality over $R$ therefore kills the valuation class
in $H^1(H,M)$. This proves the claim by the valuation criterion
of Lemma~\ref{hi:constants}.

Apply the torus case of Proposition~\ref{hi:special} on the
surface over $k_0$. The general section can be chosen horizontal.
A general hyperplane over $k$ meets the generic curve, since it
meets its projective closure and avoids its finite boundary.
The $k_0$-rational hyperplanes are
Zariski dense even over $k$. At a horizontal prime all nonzero base functions are
units, so the local ring equals that at the corresponding point
of the generic curve. Its completion therefore gives the original
$K_v$, where $b_v$ has only finitely many possible
values. This proves the proposition.
\end{proof}

\subsection{Groups with solvable identity component}

\begin{theorem}\label{hi:solvable}
Let $X/k$ be smooth and geometrically integral of positive
dimension, $K=k(X)$, and $\operatorname{trdeg}_{\Q}K\ge2$.
For every algebraic $K$-group $G$ with solvable identity
component, the map of pointed sets
\[
     H^1(K,G)\longrightarrow\prod_{v\in X^{(1)}} H^1(K_v,G)
\]
has finite fibres.
\end{theorem}
\begin{proof}
Twist by a representative of a nonempty fibre. Twisting commutes
with localization and preserves geometric solvability of the
identity component. It thus suffices to treat the trivial fibre.
We may shrink $X$ to a nonempty quasi-projective open $U$
throughout.

The finite component group $C=G/G^\circ$ has trivial localization
kernel. Indeed split a given finite torsor as a finite set over
a finite Galois extension of $K$, spreading the extension to a
connected finite \'etale cover of a smaller open. In dimension
at least two take a prime preserving connectedness as in
Proposition~\ref{hi:special}. On a curve use Hilbert irreducibility
as above. The decomposition group is the entire Galois group, so
a local point gives a fixed point and hence a global point.

Lift now to $H^1(K,G^\circ)$. By Chevalley's theorem, dividing
$G^\circ$ by the unipotent radical of its connected affine part
gives an extension $S$ of an abelian variety by a torus, since
the affine part is solvable. Conjugation acts trivially on the
torus by connectedness, and the commutator then descends to a
morphism from the product of two abelian varieties to the torus,
necessarily constant. Thus $S$ is semiabelian. The map
$H^1(K,G^\circ)\to H^1(K,S)$ is injective by twisting the
kernel sequence, since every twist of a unipotent group in
characteristic zero is split unipotent and has trivial $H^1$.

The torsor $G\to C$ under $G^\circ$ gives by extension of
structure group a class $z\in H^1(C,S_C)$. Spread these data
over $U$, shrinking once more so that $C$ is finite \'etale,
the semiabelian sequence extends, and the torus splits over a
connected finite \'etale Galois cover. At each $v\in U^{(1)}$
the lift is in the connecting image of $C(K_v)$ since its
$G$-class is trivial there. Its $S$-image therefore satisfies
Proposition~\ref{hi:choices}. This proves finiteness.
\end{proof}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author stands behind every result in this paper and assumes full responsibility for its correctness.

\end{document}